\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,enumitem,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,urlcolor=blue!55!black,citecolor=blue!55!black]{hyperref}
\hypersetup{pdftitle={Perfect--Mirsky holds for every order N other than five}}
\allowdisplaybreaks[2]
\setlist{itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\e}{\mathrm{e}}
\newcommand{\D}{\mathcal D}
\newcommand{\Pj}{\Pi}
\newcommand{\Her}{\operatorname{Her}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\repo}{https://github.com/amkokot/perfect-mirsky-all-orders}

\newcommand{\win}[2]{\href{\repo/blob/submission-draft-v1/proofs/winner-prices/#1}{#2}}
\newcommand{\cut}[2]{\href{\repo/blob/submission-draft-v1/proofs/prefix-selection/#1}{#2}}
\newcommand{\hist}[2]{\href{\repo/blob/submission-draft-v1/proofs/small-orders/#1}{#2}}
\title{Perfect--Mirsky holds for every order $N\ne5$\thanks{%
Proof sources,
exact certificates and verification instructions are available at
\url{https://github.com/amkokot/perfect-mirsky-all-orders}. We note that the proof, while valid to the best of our knowledge, is not yet a finished product, and we are actively exploring refinements and improving its exposition.}}
\author{Anand Hemmady \and Alex Kokot\thanks{Contact: \texttt{akokot.132@gmail.com}.}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Averaging powers of a cyclic permutation realizes the regular
polygon spanned by its eigenvalues. The Perfect--Mirsky conjecture
asks whether the union of these polygons fills the eigenvalue
region of doubly stochastic matrices, whose entries are
nonnegative and whose row and column sums are one.
We assemble a computer-assisted proof that this equality holds
in every order except five. Between consecutive root directions,
two polygons determine the boundary, with an explicit family
of exceptions. Following this boundary as the order increases
reduces the finite proof to the orders immediately before a
change. We exclude the remaining sectors through constraints
on permutation cycles and bounds on the cumulative loss of
eigenvector magnitude. Rescaling the latter bounds covers
arbitrarily large orders. The appendices give the common
analytic estimates, the exact finite certificates, and the
source dependencies for the complete sector assignment.
\end{abstract}

\section{The eigenvalue region}
We study eigenvalues of real $n\times n$ matrices $B$ with
\[
             B_{ij}\ge0,\qquad
             B\mathbf1=B^{\mathsf T}\mathbf1=\mathbf1.
\]
These are the \emph{doubly stochastic matrices}.
Let $\D_n$ be the set of their individual eigenvalues.
Write $\e(t)=\exp(2\pi it)$ and define
\[
   \Pj_m=\conv\{\e(j/m):0\le j<m\},
   \qquad U_n=\bigcup_{m=1}^n\Pj_m.
\]
Thus $\Pj_1=\{1\}$, $\Pj_2=[-1,1]$, and the subsequent
$\Pj_m$ are filled regular polygons anchored at $1$.
Perfect and Mirsky asked whether these root polygons fill
the eigenvalue region~\cite{perfect1965}. The counterexample at
order five~\cite{mashreghi2007} leaves the following statement.

\begin{theorem}\label{thm:main}
For every positive integer $n\ne5$,
\[
                        \D_n=U_n.
\]
At $n=5$, $U_5$ is a strict subset of $\D_5$.
\end{theorem}

The inclusion $U_n\subseteq\D_n$ has a direct construction.
A permutation matrix has one entry equal to one in each
row and column and zeros elsewhere. We use the convention
$(Px)_i=x_{P(i)}$, so an arrow $i\to P(i)$ denotes an
assigned row and column pair.
If $P$ is a cycle of length $m$ and $\omega=\e(1/m)$,
choose $v\ne0$ with $Pv=\omega v$. For any convex weights $w_0,\dots,w_{m-1}$,
\[
   \left(\sum_{j=0}^{m-1}w_jP^j\right)v
          =\left(\sum_{j=0}^{m-1}w_j\omega^j\right)v .
\]
Every point of $\Pj_m$ is therefore an eigenvalue of a
doubly stochastic matrix. Adjoining an identity block preserves
it at any order $n\ge m$, giving $U_n\subseteq\D_n$.

Equality at order four was established by Levick,
Pereira and Kribs~\cite{levick2015}. Verbeken and
Ginis~\cite{verbeken2026} prove equality for all orders
$n\ge450$ and determine the regions at orders five and six.
The proof below combines the analytic estimates
with computer-assisted sector exclusions to cover all
orders other than five.
Appendix~\ref{app:ledger} specifies their cases, source
revisions, and verification commands. The
\href{\repo}{companion repository} contains the complete proof
inputs and a source inventory, with an entry point for each
exact check.

Birkhoff's theorem gives a natural first upper bound.
It writes every doubly stochastic matrix as a convex
combination of permutation matrices. Interpreting the
weights as probabilities gives $B=\mathbb E P$ for
a random permutation matrix $P$. Since $P^*P=I$, the spectral
theorem puts $x^*Px/(x^*x)$ in the convex hull of its
eigenvalues. For $Bx=\lambda x$, this gives
\begin{equation}\label{eq:hull}
   \lambda=\mathbb E\frac{x^*Px}{x^*x}
      \in \conv U_n .
\end{equation}
The convex hull in \eqref{eq:hull} fills the inward
corners of $U_n$, leaving room for additional eigenvalues.
To exclude them, we retain a fixed eigenvector throughout
each argument. Its coordinates must satisfy all the
constraints imposed by the same averaging law.

At small orders, the discrete Fourier basis on each
permutation cycle identifies the components that could
support an eigenvalue outside $U_n$. Bounds on individual
arrows then rule out the remaining combinations.
For larger orders, we sort the coordinates by magnitude.
A permutation either exchanges some of the largest $h$
labels with smaller coordinates or preserves the set
and incurs angular loss around its cycles.
The resulting bounds keep all coordinates positive
until the full set yields a contradiction.

\section{Polygon boundaries across orders}\label{sec:geometry}
As the matrix order increases, many gaps in $U_n$
retain the same boundary. An exclusion at the largest
such order can then settle all the earlier ones.
We first identify exactly when this transfer is valid.

Throughout Sections 2--5, let $n\ge6$.
A root of unity is \emph{available} if its order is
at most $n$, and a polygon $\Pj_m$ is available if $m\le n$. A \emph{sector} consists of rays
between consecutive available root directions.
The hull bound already covers the real axis, the radial
segments to available roots, and the first sector from
$1$ to $\e(1/n)$ together with its reflection.
On that first sector, $\Pj_n$ reaches its hull chord. Any remaining counterexample has modulus less than
one and an angle strictly between two consecutive roots.

Use conjugation to orient these consecutive roots as
$\e(p/d)$ and $\e(q/e)$ with the smaller denominator first.
The interval may then lie in either half-plane.
Consecutive roots satisfy the \emph{Farey adjacency conditions}
\begin{equation}\label{eq:farey}
     2\le d<e,\qquad dq-ep=1,\qquad e\le n<d+e .
\end{equation}
These conditions imply $\gcd(d,e)=1$ and determine
the sector up to reflection. The upper endpoint of
the order range follows because
a fraction $j/k$ strictly between $p/d$ and $q/e$ satisfies
\[
       k=e(dj-pk)+d(qk-ej)\ge d+e.
\]
The mediant $(p+q)/(d+e)$ attains this denominator. Conversely,
the generation of Farey neighbors by mediants gives
\eqref{eq:farey} for consecutive roots. Within this sector write
\[
             \lambda=r\e(\alpha),\qquad
             \alpha=p/d+t/(de),\qquad 0<t<1.
\]
The parameter $t$ records the position between the two root
directions. Call a polygon \emph{incident} to an endpoint
when that endpoint is one of its vertices. Its \emph{facing side}
is the edge met by rays in the sector. For $m\ge3$ that
side has an inequality
\[
       \Re(\e(-\psi_m)z)\le\cos(\pi/m),
\]
where $\e(\psi_m)$ is its outward unit normal and $\psi_m$
is measured in turns.

\begin{lemma}[The two incident polygons]\label{lem:boundary}
Put $M=d\lfloor n/d\rfloor$. On the sector in
\eqref{eq:farey}, the radial boundary of $U_n$ is that of
$\Pj_M\cup\Pj_e$ except when
\begin{equation}\label{eq:clip}
       e=d+1,\quad n=2d-1,
       \qquad\text{or}\qquad (d,e,n)=(3,5,7).
\end{equation}
In either exceptional case $\Pj_n$ contributes a third side.
\end{lemma}

The largest available polygon incident to the $d$-root is
$\Pj_M$. The only polygon incident to the $e$-root is
$\Pj_e$, since $n<d+e<2e$. The proof compares their normalized supporting
functionals along the chord between the roots.
These functionals are affine on the chord, so a
competing polygon changes the boundary exactly when
it reaches past their crossing.
Appendix~\ref{app:farey} gives the comparison.

For fixed endpoints and fixed $M$, define the \emph{order block}
to be the integer interval
\begin{equation}\label{eq:block}
    \max(M,e)\le n\le N,\qquad
    N=\min(M+d,d+e)-1=\min(M,e)+d-1.
\end{equation}
At $N+1$ a new multiple of $d$ or the mediant changes the
incident polygons. A third side can arrive only at the odd
last order $N$. Within a block we therefore need the test
at $N$ and, if a third side arrives there, a test at $N-1$
using the original two sides.

\begin{lemma}[Transfer within a block]\label{lem:transfer}
Suppose $n\le L$ are in the same order block and the sector
has no third-side change between them. A sector conclusion
$\D_L\subseteq U_L$ implies $\D_n\subseteq U_n$ there.
In particular, transfer to an even cutoff $L$ in the block
is valid.
\end{lemma}
\begin{proof}
If $B$ has order $n$ and eigenvalue $\lambda$, then
$B\oplus I_{L-n}$ has the same eigenvalue at order $L$.
By Lemma~\ref{lem:boundary}, $U_n$ and $U_L$ have the same
radial boundary on the sector under the stated condition.
\end{proof}

For example, the sector $(d,e)=(5,9)$ has the same boundary
at orders $10$ through $13$. One test at $13$ covers the
block. For $(d,e)=(7,8)$, a side of $\Pj_{13}$ cuts the
old corner at $13$. The test at $12$ must still exclude
points outside $\Pj_7\cup\Pj_8$. Figure~\ref{fig:geometry}
shows the gap left by the hull bound and this third-side change.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/perfect-mirsky-geometry.pdf}
\caption{The geometry that determines the sector tests.
Left, $U_6$ lies inside the convex hull of all available roots,
leaving the shaded exterior gaps to exclude.
Right, the $(7,8)$ sector has the same two incident sides at
orders $8$ through $12$. At order $13$ a side of $\Pj_{13}$
extends the boundary through the old corner. A proof for $13$
therefore transfers to $12$ only if its exclusion also covers
the original two-side exterior.}
\label{fig:geometry}
\end{figure}

The angular exclusions can cover both tests at once.
Along with the identity block, append zero coordinates
to the eigenvector and keep the new labels fixed in
every permutation.
The angular arguments below use only the two original incident
polygons and comparisons with $\Pj_h$ after proving that
the $h$th largest coordinate is positive in modulus.
Such an $h$ is at most the original order. Thus the
padding preserves every polygon comparison used by those
arguments, including before a third side appears.
Each application below specifies when this stronger
form of transfer is used.

\section{Eigenvector constraints}\label{sec:tests}
The sector reduction locates a possible exterior eigenvalue.
Its exclusion now depends on whether one vector can satisfy
all the permutation constraints at that point.
Let $Bx=\lambda x$ with $\lambda\in\conv U_n\setminus U_n$.
We call such a $\lambda$ \emph{exterior}. Since
$\lambda\ne1$, the unit column sums give $\sum_i x_i=0$.
We call the planar points $x_i$ the \emph{marks}.
They span the plane because $B$ is real and $\lambda$ is
nonreal. Their hull $K$ therefore contains zero in its
interior. Row balance gives
\[
                              \lambda K\subseteq K.
\]
The hull inclusion controls the geometry of the marks.
The Birkhoff decomposition also constrains each coordinate,
as the following test makes precise.

\begin{lemma}[Permutation transport test]\label{lem:transport}
For fixed $\lambda$ and $x$, a doubly stochastic matrix
with $Bx=\lambda x$ exists if and only if
\begin{equation}\label{eq:assignment}
  \ip{w}{\lambda x}\le\max_P\ip{w}{Px}
  \quad\text{for every }w\in\mathbb C^n,\qquad
  \ip{u}{v}=\Re(u^*v).
\end{equation}
\end{lemma}
\begin{proof}
The possible images $Bx$ form $\conv\{Px:P\text{ a permutation}\}$.
Membership gives \eqref{eq:assignment}. If $\lambda x$ is
outside this convex hull, its displacement from the closest
point gives a separating $w$ that violates the inequality.
\end{proof}

\subsection{Cycle modes and assignment prices}
The violated polygon sides suggest directions in which
to test the marks. A convex combination of selected
side inequalities gives $\Re(u\lambda)>C$ for known $u,C$.
Apply \eqref{eq:assignment} with $w=\bar u x$ to obtain
a permutation with
\begin{equation}\label{eq:negative}
                         C\|x\|^2-\Re(u x^*Px)<0.
\end{equation}
On an $h$-cycle label the positions by $i_j$ so
$P(i_j)=i_{j+1}$, with indices modulo $h$. The Fourier
coefficients are
\[
   \widehat x_k=\frac1{\sqrt h}\sum_{j=0}^{h-1}
                           \e(-kj/h)x_{i_j}.
\]
The corresponding basis vectors $j\mapsto\e(kj/h)$
are the cycle's \emph{Fourier modes}. Its contribution
to \eqref{eq:negative} is
\[
       \sum_{k=0}^{h-1}
            \bigl(C-\Re(u\e(k/h))\bigr)|\widehat x_k|^2.
\]
At least one mode must have both a negative coefficient
and $\widehat x_k\ne0$. This restricts the possible
\emph{cycle types}, the collections of cycle lengths in
$P$, and identifies which coefficients need further bounds.

The same eigenvector equation supplies a second test on
the selected coefficients. Let $Y\ne0$ be the orthogonal
projection of $x$ onto selected modes on one cycle, extended
by zero elsewhere. For a side written as
$\Re(\e(-\psi)z)\le c$,
\[
  \mathbb E\sum_i
      \Re\bigl(\e(-\psi)\overline{Y_i}x_{P(i)}\bigr)
   =\Re(\e(-\psi)\lambda)\|Y\|^2>c\|Y\|^2 .
\]
The equality uses $Y^*x=\|Y\|^2$.
To bound such an assignment score, give row $i$ and
column $j$ prices $\beta_i,\gamma_j$. Any arrow bounds
$S_{ij}\le\beta_i+\gamma_j$ imply
\[
       \sum_i S_{i,P(i)}\le\sum_i(\beta_i+\gamma_i)
\]
for every permutation. These are \emph{assignment prices}.
If their total is $c\|Y\|^2$, the displayed strict score
inequality forces at least one arrow to exceed its price.
Each choice of an arrow whose score exceeds its price yields a further
quadratic constraint on the same marks.

The finite proofs enumerate these alternatives and exclude
each by positive definite quadratic forms. Lemma
\ref{lem:certificate} shows how an assignment certificate
turns the inequalities into a contradiction. Its exact
arithmetic verification and the $35$ Fourier sectors are
given in Appendix~\ref{app:fourier}.

\subsection{Loss across ordered prefixes}
For larger orders, we control the loss incurred when
a permutation sends a large mark to a smaller one. Normalize $\max_i|x_i|=1$
and order the marks so that
\[
       x_i=a_i\exp(i\phi_i),\qquad
       1=a_1\ge\cdots\ge a_n\ge0,\qquad
       \theta=2\pi\alpha,\quad \lambda=r\exp(i\theta).
\]
A \emph{prefix} is the set $[h]=\{1,\dots,h\}$ of the
largest $h$ magnitudes. A permutation preserves its
\emph{cut} when $P([h])=[h]$, and breaks the cut otherwise.
The cut is \emph{proper} when $h<n$.
Let $p_h$ be its preservation probability and put
$L_h=\sum_{i\le h}a_i$. In what follows, rank $h$
means position in this ordering of magnitudes.

\begin{lemma}[Radial and angular budget]\label{lem:budget}
Under the single Birkhoff law $B=\mathbb E P$,
\begin{align}
  (1-r)L_h &= R_h+U_h,\label{eq:budget}\\
  R_h&=\mathbb E\sum_{i\le h}(a_i-a_{P(i)}),\notag\\
  U_h&=\mathbb E\sum_{i\le h}
      a_{P(i)}[1-\cos(\phi_{P(i)}-\phi_i-\theta)] .\notag
\end{align}
The sums defining both losses are nonnegative on each draw.
For $h<n$, a break costs at least $a_h-a_{h+1}$ in
radial loss. On preservation, if $a_h>0$, angular loss is
at least
\[
  h a_h\bigl[1-\cos(2\pi\nu_h/h)\bigr],
                  \qquad \nu_h=\dist(h\alpha,\mathbb Z).
\]
Consequently,
\begin{equation}\label{eq:basic-cut}
 (a_h-a_{h+1})(1-p_h)
   +h a_h[1-\cos(2\pi\nu_h/h)]p_h
                         \le(1-r)L_h .
\end{equation}
At the full prefix $h=n$, $p_n=1$, so the angular
term alone must fit within the budget.
\end{lemma}
\begin{proof}
Project the $i$th row equation onto $\exp(i(\phi_i+\theta))$
and sum over $i\le h$. Subtracting from $L_h$ gives
\eqref{eq:budget}. The first $h$ moduli have maximal sum
among all $h$ labels, proving nonnegativity of the radial
loss. Pair each departing label with an incoming one
to obtain its gap cost.

On preservation, the principal angular errors sum to
$-h\theta$ modulo $2\pi$. Their absolute sum is therefore
at least $2\pi\nu_h\le\pi$. Reduce the absolute errors
until this sum is exactly $2\pi\nu_h$, then pairwise average.
For a pair of total angle at most $\pi$, the cosine
addition formula shows that averaging does not increase
$2-\cos u-\cos v$. Thus the minimum is attained at equal
angles. Weighting by the smallest radius $a_h$ proves
the angular bound and \eqref{eq:basic-cut}.
\end{proof}

The polygon boundary forces exterior eigenvalues close
to the unit circle. The small budget $(1-r)L_h$ in
\eqref{eq:basic-cut} therefore limits magnitude drops
whenever $\nu_h$ is appreciable.
If these bounds keep every coordinate positive through
$h=n$, the certain preservation of the full set can
force an angular cost above the budget.
When $h\alpha$ is close to an integer, the angular bound
becomes weak. There the violated side of $\Pj_h$ supplies
a complementary bound. Relative to its outward normal,
the angular errors of a preserving permutation sum to
an odd multiple of $\pi$. Comparing draws whose sums are
$+\pi$ and $-\pi$ forces a full turn around at least one
cycle of their relative permutation. This yields a bound
on changes in the radii along that cycle.

To reach the full vector, we also control groups of cuts.
Two preserved cuts trap a block of labels between them,
while two adjacent broken cuts force an additional crossing.
Accounting for these shared costs bounds the accumulated
drop more sharply than summing the individual estimates.

\section{Exclusion at large orders}\label{sec:upper}
The two incident polygons give an explicit bound on
the loss budget. Write $a_*=\min(M,e)$, so the block
ends at $N=a_*+d-1$. Their sides imply
\begin{equation}\label{eq:env}
  1-r\le 2\pi^2X(t),\qquad
  X(t)=\frac{\min\{t(de/M-t),(1-t)(d-1+t)\}}{c(de)^2},
  \qquad c=1-\frac{9.87}{2a_*^2}.
\end{equation}
At fractional position $u$ within a side of $\Pj_m$, its
radial boundary is $\cos(\pi/m)/\cos((1-2u)\pi/m)$.
Subtracting the cosines and using $\sin v\le v$ bounds
its deficit by $2\pi^2u(1-u)/(m^2\cos(\pi/m))$.
Substitute $u=Mt/(de)$ and $u=(1-t)/d$ for the
two sides to obtain \eqref{eq:env}.

\begin{proposition}[Large-order block exclusion]\label{prop:upper}
At every last order $N\ge90$, a sector admits no eigenvalue
exterior to its available polygons. The exclusion also
applies to the padded witnesses in the same block before
an additional side appears.
\end{proposition}
\begin{proof}
Multiplication by $\lambda^d$ rotates through only
$2\pi t/e$, because $d\alpha=p+t/e$. This is a
\emph{short return} of the mark hull to a nearby direction.
Together with $\lambda K\subseteq K$, it gives a lower
bound $H$ on every vertex
magnitude and a lower bound on the number of vertices.
Clip the moduli at $H$ and retain a positive lower bound,
called a \emph{floor}, through the ordered prefixes. A positive clipped drop
can occur only after all hull vertices have appeared.
The angular gaps of that prefix are therefore controlled
by the hull geometry.

Appendix~\ref{app:angular} develops the induction.
Rotating the row-test directions toward a half turn
strengthens the angular bound. The complementary chord
estimate controls the drop near integral turns.
Stopped returns and groups of cuts then bound the
accumulated loss. At each step the
calculation verifies the hypotheses of the estimate used,
updates the positive floor, and retains the moment bounds
needed at the next prefix. The full prefix is then excluded
by the tilt or chord estimate.

For $90\le N\le191$, the induction is a finite rational
calculation. The two quadratics in \eqref{eq:env} meet at
$t_*=(d-1)/(d-2+de/M)$. No $h\alpha$ with $h\le N$
crosses an integer inside the sector, since that would
give an intervening root. Thus $\nu_h(1-\nu_h)$ is a
single quadratic in $t$, and a corrected interpolation at
$t_*$ bounds the positive cost difference needed by
the tilt test throughout the sector.
The calculation checks every admissible pair $(d,e)$
and every rank, rounding lower bounds down and upper
bounds up.

For $N\ge192$, use the scale $a_*$ and the rank coordinate
$s=h/a_*$. Since $N=a_*+d-1$ and $d\le a_*$, the whole
induction takes place in $0<s<2$. When $a_*\ge8d$, bound the total drop over groups of
consecutive cuts, called \emph{packets}. When $a_*<8d$,
group cuts by the residue $hp\bmod d$. This collects
prefixes with the same rational part of their rotation,
with each residue recurring every $d$ positions.
Bounding how often each charge can occur gives a bound
on total radius loss. The calculation uses $29$
\emph{parameter boxes}, each a product of intervals
covering the rescaled geometric parameters. Each box
has $112$ intervals in $s$ and includes the extra
comparisons needed when the full prefix falls just
beyond its endpoint. The bounds apply to every integer
order represented by the box. The scalar certificates
and their outward bounds appear at the end of
Appendix~\ref{app:angular}.

In both ranges a positive radius is established before
a comparison with $\Pj_h$. With fixed zero padding this
either contradicts a padded zero or uses a polygon
available at the original order. The two incident sides
in \eqref{eq:env} are present throughout the block.
\end{proof}

\section{Finite exclusions and completion}\label{sec:completion}
Only finitely many orders remain after
Proposition~\ref{prop:upper}. We can reuse that conclusion
at smaller orders whenever the polygon boundary stays fixed.
Call a triple $(n,d,e)$ a \emph{sector incidence} at its
actual matrix order $n$. Divide the remaining incidences
into layers $b\le n<L$ and compute their block end $N$ by
\eqref{eq:block}. If $N\ge L$, Lemma~\ref{lem:transfer}
moves the conclusion to the even cutoff $L$. If $N<L$,
use the exclusion at that block end and retain the extra
test before a third side appears.

\begin{proposition}[Finite sector exclusions]\label{prop:finite}
In each layer of Table~\ref{tab:layers}, every incidence
with block end $N<L$ admits no doubly stochastic eigenvalue
in $\conv U_n\setminus U_n$.
\end{proposition}
\begin{proof}
The exact assignment is in Appendix~\ref{app:ledger}.
For $40\le N<90$, the half-turn forward bounds exclude
$1{,}399$ blocks, and the earlier finite angular proof
excludes the remaining $781$. For $26\le N<40$,
selection of a radial prefix supplies the $49$ blocks
ending at $26$ through $28$, and a common chord comparison
supplies the $253$ ending at $29$ through $39$.

At $6\le N<26$, there are $190$ blocks and $11$ third-side
changes. After separating the tests before those changes,
the $201$ tests are assigned as follows:
\[
  \underbrace{35}_{\text{Fourier certificates}}
  +\underbrace{30}_{\text{radial-prefix selection}}
  +\underbrace{136}_{\text{finite cut arguments}}
                          =201.
\]
They cover $56$, $123$, and $391$ original incidences,
respectively. The Fourier tests are listed at their actual
orders in Table~\ref{tab:fourier}. The other tests use the
finite angular lemmas and exact runs at the revisions
specified in Appendix~\ref{app:ledger}. The roster there
checks that the tests cover each incidence once, including
the orders before a third side arrives.
\end{proof}

\begin{table}[htbp]
\centering
\begin{tabular}{@{}rrrrrr@{}}
\toprule
& \multicolumn{2}{c}{$N<L$} &&
   \multicolumn{2}{c}{Transfer to $L$}\\
\cmidrule(lr){2-3}\cmidrule(l){5-6}
Orders & Blocks & Incidences & $L$ & Groups & Incidences\\
\midrule
$40$--$89$ & $2{,}180$ & $19{,}897$ & $90$ & $1{,}151$ & $13{,}758$\\
$26$--$39$ & $302$ & $1{,}224$ & $40$ & $206$ & $1{,}114$\\
$6$--$25$ & $190$ & $570$ & $26$ & $81$ & $291$\\
\bottomrule
\end{tabular}
\caption{Disjoint coverage of the lower orders. A block can cover
several original orders. The block counts precede the separation
of the tests at third-side changes.}
\label{tab:layers}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Section~1 constructs $U_n\subseteq\D_n$ for every $n$.
For $n\ge90$, take an exterior eigenvalue and apply
Proposition~\ref{prop:upper} at the end of its block.
The padding clause includes any earlier order before
an additional side.

Proceeding down Table~\ref{tab:layers}, the conclusion
is already known at the upper cutoff $L$ of each layer. A sector either
transfers to $L$ by Lemma~\ref{lem:transfer} or is excluded
by Proposition~\ref{prop:finite}. The hull bound handles
the real points, root rays, and initial chord. This proves
$\D_n\subseteq U_n$ for all $n\ge6$.

Orders one and two follow from the hull bound. At order
three, a nonreal pair has $1+2\Re\lambda\ge0$ by nonnegative
trace. The hull intersected with $\Re\lambda\ge-1/2$
is $\Pj_3$, and real eigenvalues are in $\Pj_2$.
At order four use Levick, Pereira, and Kribs
\cite{levick2015}. Appendix~\ref{app:five} gives the
order-five eigenvalue outside $U_5$.
\end{proof}

\clearpage
\appendix
\section*{Appendix contents}
\addcontentsline{toc}{section}{Appendix contents}
\begin{tabular}{@{}llr@{}}
A & \hyperref[app:five]{The exception at order five} & \pageref{app:five}\\
B & \hyperref[app:farey]{Comparison of the polygon sides} & \pageref{app:farey}\\
C & \hyperref[app:angular]{Angular estimates and prefix induction} & \pageref{app:angular}\\
D & \hyperref[app:fourier]{Fourier exclusions and assignment certificates} & \pageref{app:fourier}\\
E & \hyperref[app:ledger]{Finite coverage and exact verification} & \pageref{app:ledger}
\end{tabular}

\section{The exception at order five}\label{app:five}
The counterexample of Mashreghi and Rivard
\cite{mashreghi2007} has a nonreal eigenvalue beyond all
the candidate polygons. In the following labeling,
a small disk certifies its location.
\[
 B=\tfrac12\begin{pmatrix}
 0&2&0&0&0\\
 0&0&2&0&0\\
 1&0&0&1&0\\
 1&0&0&0&1\\
 0&0&0&1&1
 \end{pmatrix},
 \qquad
 4\det(zI-B)=(z-1)q(z),
 \qquad q(z)=4z^4+2z^3+z^2-z-1.
\]
Let $c=-.2793+.7635i$ and $s=.0005$. Direct substitution gives
$|q(c)|<.001$, $|q'(c)|>5$, and $|c|<1$. On $|w|=s$, the
terms of $q(c+w)$ besides $q'(c)w$ have magnitude at most
$.001+31s^2+18s^3+4s^4<5s$. Rouch\'e's theorem gives
a root $x+iy$ in this disk, with $-.280<x<-.278$ and $y>.763$.
It violates the supporting inequalities
\[
     y\le 1+x,\qquad
     \sqrt3\, y\le1-x,\qquad
     \sqrt{10+2\sqrt5}\,y\le(1+x)\sqrt5+1-x
\]
of the square, triangle, and pentagon, respectively. It is
nonreal and hence outside both $\Pj_1$ and $\Pj_2$.

\section{Comparison of the polygon sides}\label{app:farey}
To justify transfer between orders, we must determine
whether any polygon reaches beyond the two incident sides.
Their crossing reduces that question to one scalar comparison.
We prove Lemma~\ref{lem:boundary} following
\win{FAREY.txt}{\texttt{FAREY}}.

Let $x,y$ be the unit endpoints of the sector. For $m\ge3$,
normalize the facing-side functional by
\[
           L_m(z)=\frac{\Re(\e(-\psi_m)z)}{\cos(\pi/m)}.
\]
Thus the side is $L_m=1$, and the polygon lies in $L_m\le1$.
At fractional position $u$ between its adjacent root directions,
the excess of $L_m$ over one on the unit circle is
\[
       H_m(u)=\frac{2\sin(\pi u/m)\sin(\pi(1-u)/m)}{\cos(\pi/m)}.
\]
Each excess is affine on the chord $[x,y]$.
Among the polygons incident to $x$, the largest, $\Pj_M$,
reaches farthest. At displacement $v$ from $x$ their
functionals are $\cos v+\tan(\pi/m)\sin v$.
The only polygon incident to $y$ is $\Pj_e$, so the
two incident excesses vanish at opposite endpoints.
At their crossing a competing line has smaller excess
exactly when
\begin{equation}\label{eq:crossing}
     \frac{L_m(x)-1}{H_e(1/d)}
     +\frac{L_m(y)-1}{H_M(k/e)}<1,\qquad k=M/d.
\end{equation}
If the competing line does not improve the boundary at
this crossing, it cannot do so on either side, since
the comparison is affine toward the corresponding endpoint.
For a nonincident $3\le m<e$ the first summand exceeds one,
by symmetry of $H_m$ in $u$ and monotonicity in $m$.
The sets $\Pj_1$ and $\Pj_2$ contribute no rays inside
this nonreal sector.

For a nonincident polygon first appearing at order $m>e$,
begin with $n=m$. Write $i/d$
and $j/e$ for the fractional positions of $x,y$ at that order.
The gap contains no root of order $m$. Therefore, with
$q_0=e/d$ and $p_0=\lfloor q_0\rfloor$,
\[
  m=jd-ie,\quad 1\le i\le d-2,\quad
  j=\lceil(i+1)q_0\rceil,\quad
  e-j=\lfloor(d-i-1)q_0\rfloor .
\]
For $z=\pi/m$ define
$S_m(u)=\operatorname{sinc}(uz)\operatorname{sinc}((1-u)z)/\cos z$,
where $\operatorname{sinc}(v)=\sin(v)/v$. The concavity of
$\log\operatorname{sinc}$ gives
$1\le\tan(z)/z\le S_m(u)\le\sec z$. Also $S_m(u)$ decreases
strictly with $m$, since it equals the product of the
two tangent-to-argument ratios divided by
$1-\tan(uz)\tan((1-u)z)$.
With
\[
        I_0=\frac{i(d-i)}{d-1},\qquad
        J_0=\frac{j(e-j)}{e-k},
\]
the sum in \eqref{eq:crossing}, multiplied by $m^2$, is
\[
     e^2 I_0\frac{S_m(i/d)}{S_e(1/d)}
     + k d^2 J_0\frac{S_m(j/e)}{S_M(k/e)}.
\]
The bound $\cos(\pi/m)>1-5/m^2$ reduces this
trigonometric comparison to the integer inequality
\begin{equation}\label{eq:Bint}
           (e^2-5)I_0+(kd^2-5/k)J_0-m^2\ge0.
\end{equation}

\begin{itemize}[leftmargin=*]
\item If $i=1$ and $k=1$, then $j=3$. The uncorrected
difference $e^2I_0+kd^2J_0-m^2$ is
$6de(e-d-1)/(e-1)$, exceeding the correction $5(I_0+J_0)<20$
for $e\ge d+2$. At $e=d+1$, $m=2d-1$, the difference is
zero and both sinc ratios are strictly less than one. For the
second ratio use $\sec(\pi/m)<1+(\pi/d)^2/3\le
\tan(\pi/d)/(\pi/d)$, using $m\ge5$ and $d/m\le3/5$.
Thus the third side contributes. At the only later order $2d$,
$k=2$ gives an uncorrected difference at least $6d$ and correction
below $5(1+3/2)$.
\item If $i=1$ and $k\ge2$, use $j\in\{2k,2k+1\}$ and
$(e-j)/(e-k)\ge1-2/d$. Inequality~\eqref{eq:Bint} follows from
\[
   (k-5/(kd^2))(1-2/d)>j-2q_0+5/(jd^2).
\]
For $d\ge5$ the left side is at least $(2-5/50)3/5$ and the
right side at most $1+5/100$. For $d=4$ and $d=3$ use
$j-2q_0\le3/4$ and $2/3$, respectively. At $d=3, k=2$,
$e=7$ also satisfies the inequality since $j-2q_0=1/3$.
For $d=3,e=5,m=7$ the uncorrected difference is zero.
Both sinc ratios are less than one, with
$S_7(4/5)=S_7(1/5)<S_6(2/5)$. This gives the isolated
third-side change.
\item For $i=d-2\ge2$, use $e-j=p_0$, $m=2e-p_0d$, $k\ge p_0$,
and $J_0\ge p_0$. The left side of \eqref{eq:Bint} is at least
$2de[2p_0(d-1)-e]/(d-1)-15+10/(d-1)$.
A positive integer bracket suffices because $d\ge4$.
Otherwise $p_0=1$ and $e\in\{2d-2,2d-1\}$. Substituting
$k=2$ and $J_0=1+1/(e-2)$ gives a lower bound
$2de[2(d-1)-e]/(d-1)+d^2+2d^2/(e-2)-13$.
It is positive at $e=2d-2$ and at $e=2d-1$ for $d\ge6$.
In the remaining triples $(d,e,m)=(4,7,10),(5,9,13)$,
lower bounds on the two summands in \eqref{eq:crossing} are
$(.62690,.37405)$ and $(.70192,.33217)$, respectively.
These follow from the degree $3$ and $5$ sine bounds and
degree $6$ and $4$ cosine bounds with
$3.1415926<\pi<3.1415927$.
\item For $2\le i\le d-3$ and $k\ge2$, use $I_0\ge3/2$,
$J_0\ge2$, and $m<e+d$. After division by $d^2$ the left
side of \eqref{eq:Bint} exceeds $(q_0-2)^2/2+1/2$.
If $k=1$, use $J_0\ge(i+2)(d-i-1)/d$,
$e\ge d+1$, and $m\le2d-1$. The resulting bound is concave
in $i$ and its endpoint values are at least $6d-25$ and
$d^2+2d-41$ for $d\ge6$. At $d=5,i=2$, use $m=8$ if $e=6$
and $e\ge7$ otherwise directly in \eqref{eq:Bint}.
\end{itemize}
This exhausts the candidates. Increasing $M$ only enlarges
the union of the incident polygons, so an excluded
candidate stays excluded. The candidate $m=2d-1$ that
contributes a side is checked again at the next order
$2d$, when $M$ changes.

\section{Angular estimates and prefix induction}\label{app:angular}
The induction must retain a positive magnitude through
the final coordinate. The hull supplies an initial bound,
the angular and chord tests limit individual drops, and
transitions under $B$ control their cumulative cost.
Together these estimates prove Proposition~\ref{prop:upper}.
Let $N$ be the padded matrix order throughout this appendix.
Write $I=2\pi^2$ and take $E\ge1-r$ with $dE<1$.
At a positive prefix put
\[
  \mu_h=\frac1h\sum_{i\le h}a_i,\qquad
  s_h^2=\frac1h\sum_{i\le h}a_i^2,\qquad
  V=1/s_h^2,\qquad Z=\frac{s_h^2}{h}\sum_{i\le h}a_i^{-2}.
\]
Here $s_h$ is the prefix root mean square. After dividing
by $s_h$, $V$ is the largest squared radius and $Z$ is the
mean inverse squared radius. One has $Z\ge1$, with equality
when the first $h$ radii are equal.
We use $v_+=\max(v,0)$ and the same meaning for $[v]_+$.

Let $H$ be a lower bound on every hull vertex magnitude.
Clip the moduli at this height and set
\[
        \widetilde a_i=\min(a_i,H),\qquad
        G_h=\frac{\widetilde a_h-\widetilde a_{h+1}}{s_h}.
\]
The normalized drop $G_h$ is measured in units of $s_h$.

\subsection{The initial radius bound}\label{sub:hull}
If the hull has at least $k$ vertices of magnitude at
least $H$, its $k$th largest mark also has magnitude
at least $H$. Thus a vertex count and a radius bound
start the prefix induction. Both follow from
$\lambda K\subseteq K$.

For an angle $\vartheta$ in radians, define
\[
 \rho_K(\vartheta)=\max\{u\ge0:u\exp(i\vartheta)\in K\},
                    \qquad \ell(\vartheta)=\log\rho_K(\vartheta).
\]
On an edge with outward normal at angle $\psi$,
$\ell'(\vartheta)=\tan(\vartheta-\psi)$ and
$\ell''(\vartheta)\ge1$. A short return bounds how
negative the slope can be. If multiplication by $\lambda^m$
advances through $2\pi u\in(0,\pi)$, testing the advanced
point against that edge gives
\[
          \ell'(\vartheta)\ge
          -\frac{r^{-m}-\cos(2\pi u)}{\sin(2\pi u)}.
\]
With $1-r\le I X(t)$ and $mE<1$, this is at least $-\pi T$
for
\[
    T\ge\frac{u+mX(t)/[u(1-mE)]}{1-19.74u^2/3}
\]
when the denominator is positive. One can use the forward
return with $(m,u)=(d,t/e)$ or the reflected return with
$(m,u)=(e-d,1/d-(e-d)t/(de))$, using the corresponding
orientation.

Let $2b_i$ be the angular gaps between consecutive
vertex rays. Integrating $\ell'$ over the edges and
using the slope and curvature bounds gives
$0>\sum_i 2b_i(b_i-\pi T)$, and hence
$\sum_i b_i^2\le\pi^2T$. Cauchy--Schwarz gives strictly
more than $1/T$ vertices. Subdividing the gaps by other
rays preserves the bound. The total downward variation,
$\int_0^{2\pi}(\ell'(\vartheta))_-\,d\vartheta$, is at most
$N(\pi T)^2/2$, because on each edge the slope rises
from at least $-\pi T$ at speed at least one.
Here $u_-=\max(-u,0)$. Periodicity makes the total upward
variation equal to the downward variation.

For the radius bound, take the first $d$ iterates of a
unit mark under multiplication by $\lambda$.
Their radii are $r^j$, $0\le j<d$. Since $0<t<1$,
their directions retain the cyclic order of the
$d$th roots, with spacings differing by at most $t/e$ turns.
Disjoint arcs from these iterates can be transported by the
same rotation to the minimum direction. Averaging the variation
bound over those arcs loses at most $N(\pi T)^2/(2d)$ in log
radius, and transporting the iterates contributes at most
$(d-1)(-\log r)$. If the minimum lies less than $t/e$ after
an iterate, projections of that iterate and its $d$-step
return give the same bound. The short-arc comparison in
\win{FLOW.txt}{\texttt{FLOW}, Section 1} uses $T\ge1/e$,
$9N\ge16d$ and $\cos(\pi/e)\ge3/4$. Thus one can take
\begin{equation}\label{eq:H}
                     H=1-(d-1)E-\frac{9.87NT^2}{2d}.
\end{equation}

\subsection{Tilted angular tests}\label{sub:tilt}
To increase the angular cost on preserving draws, rotate
the original test directions $\exp(i(\phi_i+\theta))$
toward a half turn in the total mismatch. This is the
\emph{tilt}. Allocate a total angle $2\pi y$ with a
common sign. The gain must account for the cost of
this extra rotation.

Let $Q=\sum_{i\le h}1/a_i$, $\nu=\dist(h\alpha,\mathbb Z)$ and
assume $h a_h\ge37$. For $z\in[0,1/2]$, the least cost of
angular errors of total absolute size $2\pi z$ is
\[
 C(z)=\min_{\substack{0\le u_i\le\pi\\\sum_i u_i=2\pi z}}
                    \sum_{i\le h}a_i(1-\cos u_i).
\]
At the minimizing angles the derivatives agree,
$a_i\sin u_i=k$. The angles $u_i=\arcsin(k/a_i)$ satisfying
the total constraint exist with $k\le2\pi z/Q$.
At these slopes the tangent lines support the costs on
$[0,\pi]$, since $k/a_i\le\pi/37$. Hence $C'(z)=2\pi k$.
The trial angles $u_i=2\pi z/(Q a_i)$ also give
$C(z)\le I z^2/Q$. The sine bound on these angles yields
$k\ge(799/800)(2\pi z)/Q$. Moreover
$1\le\mu_h Q/h\le1+(Z-1)/4$, by summing
$v^2+v^{-2}-2\ge4(v+v^{-1}-2)$ over ratios of pairs of radii.

For $0\le y\le1/2-\nu$, use the minimizing angles at $y$
to tilt the row targets. The expected cost increases by
$rC(y)$, while preservation now costs at least $C(\nu+y)$.
Subtract $C(y)$ before integrating the lower bound on $C'$.
A break still pays the clipped gap as in \eqref{eq:budget},
giving
\begin{equation}\label{eq:tilt}
 \begin{split}
 (G_h-D_y)(1-p_h)+W_y p_h&\le0,\\
 D_y&=I(hX(t)+y^2/h),\\
 W_y&=I(\eta\nu(\nu+2y)/h-hX(t)),\\
 \eta&=\frac{799}{800[1+(Z-1)/4]} .
 \end{split}
\end{equation}
At the full tilt $y=1/2-\nu$, $W_y$ has the sign of
$F=\nu(1-\nu)-h^2X(t)/\eta$. If $F>0$, the full prefix
is impossible. At a proper cut $p_h<1$, and retaining
the preservation cost yields
\[
           G_h+\frac{W_y}{1-p_h}\le D_y+W_y\le\frac{I}{4h}.
\]
This form combines directly with the stopped return below.

For the finite induction, put $D=de$ and $x_*=t_*$ from
Section~\ref{sec:upper}. Both pieces of $F$ have the same
quadratic coefficient $(1/(c\eta)-1)h^2/D^2$. Therefore the
piecewise linear interpolant through
\[
     (0,F(0)),\qquad
     \left(x_*,F(x_*)-(1/(c\eta)-1)
                       \bigl[h\max(x_*,1-x_*)/D\bigr]^2\right),
     \qquad(1,F(1))
\]
is a lower bound on the full sector. Indeed the deficit below
each secant is its quadratic coefficient times the squared
interval length times $u(1-u)$ at relative position $u$.
Comparing this line with $\nu$ also bounds intermediate
tilts. The checker uses the corrected value at the
crossing to choose between the tilt and chord tests.

\subsection{The local chord estimate}\label{sub:chord}
Near an integral value of $h\alpha$, the angular mismatch
in \eqref{eq:basic-cut} is small. If $a_h>0$, exteriority
still gives a violated side of $\Pj_h$.
The following estimate converts that violation into a
gap bound.
For this comparison divide the full vector by $s_h$,
writing $v_i=x_i/s_h$. The first $h$ marks then have
mean square one, and their last radius is
$\rho=a_h/s_h$. At a proper cut the next drop in
this scale is $\delta=(a_h-a_{h+1})/s_h$.
The quantities $V,Z$ bound the largest squared radius
and mean inverse squared radius as above.
Set $b=1-r^2$, $L=hb/|1-\lambda|$, and choose $z,f_0$ with
\[
     2<z\le|1-\lambda^2|/b,\qquad
     f_0\ge\frac{3.6(1+Vh/18)}{z(z-1.2)} .
\]
\begin{lemma}[Chord estimate, \win{AXIS.txt}{\texttt{AXIS}}]
\label{lem:chord}
Suppose $\lambda\notin\Pj_h$, $a_h>0$, and
\[
 h\ge45,\qquad Z\le17/15,\qquad V\le1.305,\qquad
 f_0\le1/30,\qquad h\rho^2\ge24+128(V-1.18)_+ .
\]
Then $h<N$. At a proper cut let
$\delta=\rho-a_{h+1}/s_h$ in the normalized scale. One has
\begin{equation}\label{eq:axis}
 h\delta(2\rho-.1\delta)
     <K_h,\qquad
 K_h=10+11(Z-1)+7.3L^2+.4hf_0 .
\end{equation}
\end{lemma}
The condition $h<N$ excludes the full prefix.
At a proper cut the left side increases on
$0\le\delta\le\rho$, so a lower bound $0<q_0\le\rho$
with $.1K_h<hq_0^2$ gives the gap cap
\begin{equation}\label{eq:chord-cap}
       G_h\le
       \frac{K_h}{h\bigl(q_0+\sqrt{q_0^2-.1K_h/h}\bigr)} .
\end{equation}
Clipping the radii can only reduce the normalized gap.
The induction can therefore use a lower bound on $\rho$
and upper bounds on the moments and spectral ratios
in $K_h$.

To understand why this side comparison is stronger, rotate
arrivals by the conjugate side normal so that the violated
inequality is $\Re(\e(-\psi)\lambda)>\cos(\pi/h)$.
On preservation the ratios of the rotated arrivals to
their row marks have product $-1$. Their principal
arguments therefore sum to an odd multiple of $\pi$.
The proof first retains draws whose row errors lie in
$[-1.30,1.30]$ and sum to $\pm\pi$. Draws with larger errors or additional half turns have
enough squared displacement to be bounded directly. For two independent retained draws of opposite
sign, the relative errors lie in $[-2.60,2.60]$ and sum to
$2\pi$ after orientation. For a closed cycle, the sum of
its principal phase increments is $2\pi$ times an integer,
its \emph{winding number}. At least one cycle of the
relative permutation therefore has positive winding.

Unless the displacement is already large enough, the
angular estimate forces this cycle to contain $qh$
labels with $q>2/3$.
Let $\mathcal C$ be this cycle and $\mathcal P$ its
permutation. Define the omitted squared mass and the
reciprocal sum by
\[
 Y=\frac1h\sum_{i\in[h]\setminus\mathcal C}|v_i|^2,\qquad
 W=\frac1h\sum_{i\in\mathcal C}
                      \frac1{|v_i||v_{\mathcal P(i)}|}.
\]
Keep these radii and assign auxiliary phase increments
totaling $\pi$, proportional to the inverse adjacent
products. The corresponding shift changes sign at the
wrap and has lowest squared difference eigenvalue
$4\sin^2(\pi/(2qh))$. Subtracting the cost of the
auxiliary angles gives
\[
 \frac{1}{h\kappa_h}\sum_{i\in\mathcal C}
          (|v_{\mathcal P(i)}|-|v_i|)^2
 \ge \frac{1-Y}{4q^2}-\frac{(2\pi/h)^2}{4\kappa_h W},
 \qquad \kappa_h=4\sin^2(\pi/h).
\]
The same bound applies in the comparison with a shift
by one cycle step. If both squared differences are small,
almost all mass lies on the winding cycle, concentrated
in its first nonconstant Fourier modes $k=\pm1$.
Their coefficient product is controlled by the complex
second moment $h^{-1}\sum_{i\le h}v_i^2$.

The variance comparison uses a fixed support axis for
both signs. In the frame of a row mark, its weight correction is
real. The mixed term in the variance expansion therefore uses
only the imaginary displacement. Completing squares there
costs at most $11(Z-1)/h^2$. An exit retains its real deficit
$\delta$ and squared-radius loss
$\rho^2-(\rho-\delta)^2$. The prefix mean and complex second moment are bounded
using $|1-\lambda|$ and $|1-\lambda^2|$, respectively.
Combining these bounds with the direct displacement
estimates for the discarded draws gives \eqref{eq:axis}.
The full pair estimates, variance decomposition and
scalar checks are in
\win{AXIS.txt}{\texttt{AXIS}, Sections 2--4}.

\subsection{Stopped returns and groups of cuts}\label{sub:packets}
Summing individual gap bounds can exhaust the initial
magnitude before the induction reaches the full vector.
To bound their combined loss, follow transitions under
$B$ for $d$ steps, stopping at the first exit from the
prefix. This \emph{stopped return} controls angular
motion and exported magnitude simultaneously.

Let $N_h$ be the expected number of departing labels
under one permutation draw. At a positive clipped drop,
the prefix contains every hull vertex.
For each starting label $i\le h$, use a chain with
$\Pr(X_{j+1}=k\mid X_j=l)=B_{lk}$ and stop at its first
exit from $[h]$ or at time $d$.
For a chain state $X_j$, the row equations give
$\mathbb E[\lambda^{d-j-1}x_{X_{j+1}}\mid X_j]
=\lambda^{d-j}x_{X_j}$. The stopped process is therefore a martingale.
Let $2b_i$ be the forward gap to the next prefix ray,
with zero at ties. In row $i$'s frame, test it with
$\Re+\tan(\min(b_i,s))\Im$, where $0<s<\pi/2$. A surviving mark
scores at most its modulus because there is no prefix ray in
the open gap. A first exit at step $j+1$ can contribute at most
$r^{d-j-1}a_{h+1}(\sec s-1)$ in excess. Surviving mass at
any label is at most one by the column sums. Summing the drifts
and the exit contributions yields, with $\Delta_0=2\pi t/e$,
\[
  U_h+(\sec s-1)a_{h+1}N_h\ge
   \frac{r^d}{1+r+\cdots+r^{d-1}}
   \left[\sin(\Delta_0)\sum_{i\le h}a_i\tan(\min(b_i,s))
         -h\mu_h(1-\cos\Delta_0)\right]_+ .
\]
The gap sum bound and \eqref{eq:budget} turn this into
\begin{equation}\label{eq:stopped}
          G_h N_h\le R_h/s_h\le A N_h+B_0 ,
\end{equation}
for the explicit prices $A=I/(h^2-9(9.87)/2)$ and
$B_0=I B'(t)$ of \win{FLOW.txt}{\texttt{FLOW}, Section 3}.
In detail, if
\[
 \epsilon_0=\frac{Z-1}{(1+1/\sqrt V)^2},\qquad
 c_0=(1-dE)(1-19.74/(3e^2))
       \left[1-\frac{(hT-1)_+/4+\epsilon_0}{1-\epsilon_0/2}\right]_+,
\]
then $B'(t)=[hX(t)-(c_0t/e-ht^2/e^2)/d]_+$.
If $G_h>A+B_0$, use $N_h\le R_h/(s_hG_h)$ in
\eqref{eq:stopped} to obtain
\[
         R_h/s_h\le\frac{B_0G_h}{G_h-A}\le A+B_0.
\]
Call a cut \emph{active} if its drop exceeds $A+B_0$.
The radial loss bound at the first active cut then
restricts the cost available to all subsequent cuts
in the interval.

A draw that preserves many active cuts traps many disjoint
sets of labels. We bound their combined angular cost by
moving marks into a disk of radius $z_*>0$.
Let $\mathcal Rv=v\min(1,z_*/|v|)$, with $\mathcal R0=0$,
be the radial projection onto that disk. Its convex potential is
\[
     \Phi(v)=\frac{2\ip{\mathcal Rv}{v}-|\mathcal Rv|^2}{2z_*}.
\]
The projection inequality gives
$\Phi(u)-\Phi(v)-\ip{\mathcal Rv}{u-v}/z_*
\ge |\mathcal Ru-\mathcal Rv|^2/(2z_*)$.
The expected prefix deficit of $\Phi$ is at most the deficit of
the radii since $\Phi$ is increasing and $1$-Lipschitz in radius.
Take the interval from the first active cut $i$ to
an end $h$, with span $j=h-i$. Sum this inequality over
rows $i+1,\dots,h$, testing against the row marks
rotated by $\alpha+q_*$ turns.
The expected squared displacement cost is at most
$I(L_*+j q_*^2)$, where
$L_*=\min(hX,R_i/I+jX)$ and $X\ge X(t)$.

If $\ell$ active cuts are preserved, each consecutive pair
$b<c$ traps the invariant set $\{b+1,\dots,c\}$.
There are $(\ell-1)_+$ disjoint such blocks.
Assume
$\dist(m(\alpha+q_*),\mathbb Z)\ge u>0$ for every
$1\le m\le j$. In each block, telescope around the cycle
of its first mark, whose modulus is at least $z_*$.
A cycle of length $m$ then costs at least
$I z_* k_*u^2/m$, where
$k_*=\max(.4,1-9.87u^2/3)$. This uses the chord between
the first projected mark and its rotated return, and
Cauchy--Schwarz along the cycle. Block lengths sum to at most
$j$, so
\[
         \mathbb E(\ell-1)_+^2\le
             \frac{j(L_*+j q_*^2)}{z_* k_* u^2}.
\]
Writing the right side as $t_0$ gives
$\sum p_i=\mathbb E\ell\le1+\min(t_0,\sqrt{t_0})$
over the active cuts. The two bounds use integrality
and Cauchy--Schwarz, respectively.
At the end of the vector, certain preservation of the
full set supplies one of these cuts. The argument
therefore also bounds the \emph{tail}, the labels
beyond the current prefix, even when some marks vanish.

\paragraph{Adjacent breaks.}
Preservation is costly across several cuts, but adjacent
breaks also impose a shared cost. Accounting for it
improves the bound on a run of cuts with sufficiently
large angular mismatch before tilting.
The finite calculation uses the sufficient conditions
\[
 \nu_h(t_*)\ge \frac{2h}{de},\qquad
 \eta\nu_h(t_*)^2\ge2h^2X(t_*).
\]
The radial bound \eqref{eq:env} and the Lipschitz bound on $\nu_h$
then make the preserving cost at least twice the
available budget throughout the sector. Hence
$R_h\le h\mu_h E(1-2p_h)$ and hence $p_h\le1/2$.
To quantify the extra radial cost of adjacent breaks, put
$D_{ij}=\min(i,j)-|P([i])\cap[j]|$ for $[i]=\{1,\ldots,i\}$.
The radial deficit at $i$ is $\sum_jD_{ij}(a_j-a_{j+1})$.
If cuts $i$ and $i+1$ both break, then
$D_{i,i+1}+D_{i+1,i}\ge1$. With neighboring gap products from
these terms, summing squares and taking expectations cancels
the $p_i$ in the bound. For a run $[b_0,h]$ satisfying these conditions, the result is
\[
       \frac{\widetilde a_{b_0}-\widetilde a_{h+1}}{s_{b_0}}
                         \le \frac E2\left(\sum_{i=b_0}^h i+h\right).
\]
The bound halves the individual radial rate, at the
expense of one endpoint charge. The probability
allocation and the sum of squares argument are in
\win{FLOW.txt}{\texttt{FLOW}, Sections 4--5}.

\subsection{Finite prefix induction}
\label{sub:finite-induction}
We can now turn the gap bounds into a lower bound
at the next coordinate. Each grouped cost was measured
in units of the root mean square $s_b$ at its starting
prefix. Retaining this scale lets the induction use
the grouped estimate directly.
For $90\le N\le191$, retain decreasing lower bounds $f_i$ on
$\widetilde a_i$ and upper bounds $\sigma_i$ on $s_i f_i/\widetilde a_i$.
Start at $H$ through $1+\lfloor1/T\rfloor$. A bound $Q_*$ on
$(\widetilde a_b-\widetilde a_{h+1})/s_b$ gives
$\widetilde a_{h+1}\ge(\widetilde a_b/f_b)(f_b-\sigma_b Q_*)$.
Use the best allowed single-cut, packet or run bound, capped at
$f_h$. For its start $b$, put $f=f_{h+1}$ and take
\[
      \sigma_{h+1}^2
       =\frac{b\sigma_b^2+(h-b)(f_b/H)^2+(f/H)^2}{h+1}
\]
with outward rounding. This follows by splitting the mean
square before and after rank $b$ and using
$f/\widetilde a_{h+1}\le f_b/\widetilde a_b$ and $a_i\le \widetilde a_i/H$.
At each step use
\[
 V\le\left(\frac1h\sum_{i\le h}f_i^2\right)^{-1},
 \qquad
 Z\le
 \min_{u\in\{.98,.90,.80\}}
 \left(1+\frac{1}{2uh}\sum_{i\le h}
             \max\{(1-u)^2,(f_i^2-u)^2/f_i^2\}\right)^2.
\]
The bound on $Z$ uses the arithmetic--geometric mean inequality on $s_h^2$ and
$u^2h^{-1}\sum a_i^{-2}$, followed by convexity of
$v+u^2/v$ on $[f_i^2,1]$. Together with the rank and spectral bounds, these estimates
verify the hypotheses of \eqref{eq:tilt} or \eqref{eq:axis}.
Either estimate excludes the full prefix.

\subsection{Uniform prefix induction}\label{sub:uniform}
The number of coordinates grows with $N$, but the
rescaled index $s=h/a_*$ stays in $(0,2)$, where
$a_*=\min(M,e)$. Bounding how often each charge can
occur in this interval gives one calculation valid
at arbitrarily large orders.

Let $f(s)$ be a decreasing piecewise constant floor for
$\widetilde a_i$ at $s=(i-1)/a_*$.
A \emph{price} here is an upper bound on the scaled drop
$a_*(\widetilde a_h-\widetilde a_{h+1})$ or on a grouped
sum of such drops. A \emph{visit} is an index at which
that price is charged. Suppose successive charges of one
type are at least $j$ positions apart and at least
$\delta_*>0$ apart in $s$. In any left-open time interval
of length $x>0$, the number of visits divided by $a_*$ is at most
\begin{equation}\label{eq:clock}
   \mathcal N(x)=\min\!\left\{
      \max\!\left(\frac{k}{A},\left(1+\frac1k\right)\frac{x}{j}\right),
      \frac{\lceil x/\delta_*\rceil}{A}\right\},
   \qquad k=\lceil Ax/j\rceil ,
\end{equation}
where $A\le a_*$ is fixed on the parameter box. Omit the
second term if $\delta_*=0$ and set $\mathcal N(0)=0$. For at most $k$ visits, division by $a_*$ gives a count
at most $k/A$. For $m>k$ visits, their separation gives
$(m-1)j<a_*x$. A price increase of $c_*$ starting at
time $l$ and expiring at $s_*$ thus costs at most
$c_*\mathcal N((\min(y,s_*)-l)_+)$ through time $y$. This charges
each increase only for the visits that can use it.

Divide the normalized rank interval into $112$ equal
subintervals, called cells. To price one cell $(l,l+w]$,
use a prospective radius floor
$z_*=(f(l)^2-K_{\max}w/l)^{1/2}$. Verify the moment hypotheses using this prospective floor.
There are fewer than $a_*w$ cuts before any later rank
in the cell. Induction with the chord bound
\eqref{eq:axis} then limits each squared-radius drop
to $K_{\max}/(a_*l)$, keeping the radius above $z_*$. The moment bounds
follow from integral averages of the decreasing
squared floors and increasing reciprocal fees. After pricing
the cell, the permanent floor is $H$ minus the cumulative
price increases weighted by \eqref{eq:clock}. This is
a floor for every integer rank represented by the cell.
In a residue-return box use
$y=(s^2X_{\rm sc}/(\eta\nu)-\nu)_+/2$ with
$X_{\rm sc}=a_*^2X(t)$. The positive part vanishes beyond
a finite residue threshold, providing a finite list
of excess prices. In the packet boxes the spacing is
the packet length, and the preceding bound on $\sum p_i$ limits its total
excess price. Table~\ref{tab:clock} gives the outward
extrema. Each cell and end extension checks the joint condition
on $h a_h^2$ and $V$.

\paragraph{Parameter cover.}
The ratios $u=d/a_*$, $v=e/a_*$ and $m=M/a_*$
place the admissible geometry in bounded intervals.
For packet prices, where $d/a_*\le1/8$, divide $d$
into consecutive ranges starting at
\[
                2,3,4,5,7,11,15,18,21,24,
\]
with the last range unbounded. For a range $D\le d\le F$,
use $A=\max(193-F,8D)$ and $U=\min(1/8,F/A)$.
For the unbounded range use $A=8D$ and $U=1/8$.
These are bounds $A\le a_*$ and $u\le U$ because
$a_*+d=N+1\ge193$. The price formulas are in
\win{CLOCK.txt}{\texttt{CLOCK}, Section 3}.

For $u>1/8$, exactly one of $M=a_*$ and $e=a_*$
holds. They are unequal since $\gcd(d,e)=1$.
If $M=a_*$, then $u=1/k$, $1\le k\le7$, and
$1\le v\le1+1/k$. Split the $k=1$ range at
$v=9/8$ and $3/2$, producing nine boxes.
If $e=a_*$, then $v=1$, $2\le k\le8$ and
$1/k\le u\le1/(k-1)$. Split $k=2$ at $5/8$ and
$3/4$, and $k=3$ at $5/12$, producing ten boxes.
For each such box $u_0\le u\le U$, one can take
\[
        D=\left\lceil\frac{193u_0}{1+u_0}\right\rceil,
        \qquad
        A=\max\{D/U,193/(1+U)\}.
\]
The two incident-side estimates give the prices of
\win{CLOCK.txt}{\texttt{CLOCK}, Section 4}.
This accounts for all $19$ residue-return boxes.

The scaled radial bound uses $X_{\rm sc}=a_*^2X(t)$.
In each box it gives $1-r\le I W_*/(d a_*^2)$
with $W_*\le.376$ for $d=2$ and $W_*\le.501$ otherwise.
The root separation bounds used in the chord estimate are
\[
   d|1-\lambda|\ge3.6,\qquad
   z\ge
   \begin{cases}
       .314\,a_*,&d=2,\\
       .19\,a_*^2,&d\ge3.
   \end{cases}
\]
They imply $f_0\le1/30$ and
$7.3L^2+.4hf_0<K_0-10$, with $K_0=11.2$ for $d=2$
and $K_0=10.1$ otherwise. Thus take
$K_{\max}=K_0+22/15$ in the prospective floor.
The same cell verifies $V\le1.305$, $Z\le17/15$,
$h a_h\ge37$, and $h a_h^2\ge24+128(V-1.18)_+$.
The floor starts after the guaranteed hull vertices.
For the nine bounded packet ranges, the full prefix can
fall beyond the chosen time endpoint by at most $1/A$.
Extend the last certified floor constantly over that
length when bounding the moments, then check the full
prefix. These are the nine \emph{end extensions}.
All $112$ cell updates and these extensions satisfy the
joint conditions in \win{clock.py}{\texttt{clock.py}}.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Charge rule & Boxes & Cells & $h a_h^2\ge$ & $V\le$ & $Z\le$\\
\midrule
Packets & $10$ & $1{,}120$ & $29.997330$ & $1.158394$ & $1.132158$\\
Residue returns & $19$ & $2{,}128$ & $55.264270$ & $1.298480$ & $1.127807$\\
\bottomrule
\end{tabular}
\caption{Outward rank and moment bounds in the uniform calculation.}
\label{tab:clock}
\end{table}

\section{Fourier exclusions and assignment certificates}\label{app:fourier}
At small orders, the cycle calculation reduces exteriority
to finitely many alternatives for the marks.
Each \emph{case} consists of quadratic inequalities on
$x$ and a convex polygon enclosing $\lambda$.
The inequalities record the cycle modes and arrows
required by Section~\ref{sec:tests}. A positive definite
certificate will exclude each such case.

For each actual order in Table~\ref{tab:fourier}, restrict
$\conv U_n$ to the sector and intersect it with the
exterior half-planes of the facing sides. The closure
is a polygonal \emph{cell} containing any exterior
witness in the case. Its vertices are intersections of
the side lines and the sector boundary.
Using the sides at the actual order gives the correct
cell for each test before or after a third-side change.

A mode with zero coefficient $C-\Re(u\e(k/h))$ in
\eqref{eq:negative} is \emph{neutral}. It can persist
as $\lambda$ approaches a polygon side, so the prices
must allow equality there.
On a regular cycle mode, call a cyclic shift \emph{tight}
if it attains the side's support value. Choose prices
that agree exactly with the scores of these shifts.

Express the scores in the selected Fourier coefficients.
For shift $j$ the row and column prices combine as
$A+Z_j^*DZ_j$, where
$Z_j=\operatorname{diag}(\e(jk/h))$ is the action of that
shift on the selected Fourier indices $k$.
Agreement on two tight shifts determines the prices
entry by entry. Shifts giving the same phase on a
repeated mode have conjugate price conditions.
Pair arrivals from outside the cycle with missing columns
and bound them using the remaining positive cycle costs.
This yields the $50$ \emph{joint assignments} of
\win{JOINT.txt}{\texttt{JOINT}, Sections 1--4}, each
a common assignment bound on the selected modes.
The other cases identify an arrow exceeding its price
in a second permutation, as in Section~\ref{sec:tests}.
Each resulting system of quadratic constraints is
excluded by the following certificate.

\begin{lemma}[Assignment certificate]\label{lem:certificate}
Let $X$ be the $n\times(n-1)$ matrix whose first
$n-1$ rows form $I_{n-1}$ and whose last row is
$-\mathbf1^{\mathsf T}$. Write $x=Xy$, $y\ne0$.
Suppose a case has $y^*H_s y\le0$ and
$\lambda\in\conv Z_0$ for a finite set $Z_0$.
Either of the following certificates excludes the case.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item A nonnegative combination of the $H_s$ is positive definite.
\item There is a complex $n\times(n-1)$ matrix $W$ and
Hermitian $(n-1)\times(n-1)$ prices $A_i,D_j$ such that
each matrix below becomes positive definite on adding
its own nonnegative combination of the $H_s$:
\begin{align}
 A_i+D_j-\Her(W_i^*X_j),&\qquad 1\le i,j\le n,\notag\\
 \Her(zW^*X)-\sum_i(A_i+D_i),&\qquad z\in Z_0 .
 \label{eq:price}
\end{align}
Here $W_i,X_j$ are rows and $\Her(S)=(S+S^*)/2$.
\end{enumerate}
\end{lemma}

\begin{proof}
A positive definite nonnegative combination of the
$H_s$ contradicts $y^*H_s y\le0$.
Under (ii), the forms in \eqref{eq:price} are strictly
positive on $y$ even before the combinations are added,
because each added form is nonpositive there.
Evaluating on $y$ and averaging the first family
against $B_{ij}$ gives
\[
     \Re((Wy)^*Bx)<\sum_i y^*(A_i+D_i)y.
\]
Summing the second family against convex weights for $\lambda$
gives
\[
     \sum_i y^*(A_i+D_i)y<\Re((Wy)^*\lambda x).
\]
The unit row and column sums give the common middle term.
Together the inequalities contradict $Bx=\lambda x$.
\end{proof}

\paragraph{Verification of strictness.}
The certificate requires strict positivity of the exact
matrices. A numerical search proposes the prices and the
nonnegative coefficients, or \emph{multipliers}, of the
forms $H_s$. The verifier reconstructs each hypothesis
and checks positivity by integer operations with
explicit bounds on the trigonometric inputs. In
\win{verify.py}{\texttt{verify.py}}, evaluate Machin's identity
\[
           \pi=16\arctan(1/5)-4\arctan(1/239)
\]
with $24$ alternating terms per arctangent. This bounds
$\pi$ within $2\cdot10^{-24}$. After angle reduction, the cosine
series through degree $48$ has remainder less than $10^{-30}$.
Together with grid rounding this gives error less than
$10^{-22}$ per real component. Inverse square roots come
from integer bounds. For a required reciprocal of a sine, cosine, or
$2\times2$ determinant used to intersect side lines,
the denominator is greater than $.24$ in absolute value
after accounting for error.

The basic trigonometric and algebraic quantities have
modulus at most one and absolute error below $10^{-21}$.
Define a polynomial's \emph{mass} as the sum of absolute
coefficients. Expanding products in the input errors
gives reconstruction error below $10^{-12}$ for degree
at most eight and mass at most $10^8$. The degree and mass bounds in
\win{PAPER.txt}{\texttt{PAPER}, Appendix B}
apply to the reconstructed hypotheses as well as to the
price forms. In particular, if $\mu_*$ is the largest
multiplier sum for any one form and $w_*$ bounds the real
and imaginary components of $W$, the replay checks
$1000\mu_*+160w_*\le10^8$. A zero mode cost is recognized by equality of its angles
modulo a full turn. The signs of the other costs are
decided from their enclosing rational intervals.

For the price matrices, build the upper triangular entries at
grid scale $10^{12}$ and complete them by conjugation.
Subtract $(10^7+2m)I$ in these units when the dimension
is $m$. The $10^7$ reserve pays for reconstruction error and
$2m$ pays for grid rounding.
Remove one row and column at a time using
\[
  \begin{pmatrix}A&b\\b^*&p\end{pmatrix}>0
       \quad\Longleftrightarrow\quad
             p>0\ \text{ and }\ A-bb^*/p>0 .
\]
The matrix $A-bb^*/p$ is the \emph{Schur complement},
and $p$ is the pivot.
Round each component of the quotient down, then subtract
$2kI$ at the new dimension $k$. The result bounds the
exact Schur complement from below in Hermitian order,
since the component errors have operator norm at most
$2k$. Positive pivots through dimension zero therefore
certify strict positivity.
For the two-form combinations and auxiliary Fourier
inequalities, exact leading principal minors provide
an alternative positivity check.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}rlrrr@{}}
\toprule
Order & Pairs $d:e$ & Joint & Rows & Strict checks\\
\midrule
$6$ & $2:5,3:4,3:5,4:5$ & $3$ & $81$ & $2{,}597$\\
$7$ & $2:7,3:5,4:5,4:7$ & $5$ & $209$ & $9{,}298$\\
$8$ & $2:7,3:7,3:8,4:5,5:6$ & $8$ & $259$ & $12{,}819$\\
$9$ & $2:9,3:7,5:6,5:7,5:8,5:9$ & $11$ & $491$ & $28{,}696$\\
$10$ & $2:9,3:8,4:7,5:6,6:7$ & $7$ & $431$ & $35{,}672$\\
$11$ & $2:11,3:10,3:11,4:9,4:11,5:7,6:7,6:11$ &
  $14$ & $1{,}521$ & $187{,}241$\\
$12$ & $2:11,5:8$ & $1$ & $248$ & $36{,}331$\\
$13$ & $5:9$ & $1$ & $243$ & $41{,}646$\\
\midrule
& $35$ sectors & $50$ & $3{,}483$ & $354{,}300$\\
\bottomrule
\end{tabular}
\caption{Fourier sectors at the actual tested order. Rows include
joint assignments. Additional matching checks and auxiliary
Fourier inequalities are counted separately.}
\label{tab:fourier}
\end{table}

\paragraph{Case construction.}
The certificate is valid only with the hypotheses of its
case. The following modules reconstruct those hypotheses
and supply the auxiliary inequalities.
For orders $6$ through $10$ use
\win{UNIFIED.txt}{\texttt{UNIFIED}} and
\win{UNIFIED-10.txt}{\texttt{UNIFIED-10}}. These give the cycle-mode case decompositions and the
assignment inequalities, including contributions from
labels outside the selected cycles.
At order $11$ use, in the order of the pairs in
Table~\ref{tab:fourier},
\win{BALANCE-11.txt}{\texttt{BALANCE-11}},
\win{THIRDS.txt}{\texttt{THIRDS}} with
\win{TRIPLE.txt}{\texttt{TRIPLE}} for both third-root sectors,
\win{FOURTHS.txt}{\texttt{FOURTHS}} for the two fourth-root
sectors, then \win{RELAY.txt}{\texttt{RELAY}},
\win{SIXTHS-7.txt}{\texttt{SIXTHS-7}} and
\win{SIXTHS-11.txt}{\texttt{SIXTHS-11}}. Keep the $11$-gon
side in the hypotheses of \texttt{SIXTHS-7} even though
the price vertices can use the enclosing larger triangle.
For cases involving three third-root modes at ten and
eleven, keep the auxiliary Fourier coefficient bound
of \texttt{UNIFIED-10}, Section 7, using the directions
specified there. At $12$ and $13$ use
\win{BALANCE-12.txt}{\texttt{BALANCE-12}},
\win{RINGS-8.txt}{\texttt{RINGS-8}},
and \win{PENTAGONS-13.txt}{\texttt{PENTAGONS-13}}. Use the
price lemma of \win{RINGS-9.txt}{\texttt{RINGS-9}} but
generate the cases in the current sector.
The \texttt{BALANCE} cases use $5{,}442$ additional
checks of quadratic bounds for matchings and the three
auxiliary Fourier inequalities in
\win{PROOF.txt}{\texttt{PROOF}}. Those prerequisites
are local inequalities on Fourier coefficients.
The current checker generates and checks every Fourier case in
the table, including the displayed arithmetic reserve.

\section{Finite coverage and exact verification}\label{app:ledger}
Each sector needs a valid exclusion at its actual order.
The index and source revisions below specify this
coverage. A \emph{replay} reruns an exact checker
on the fixed inputs.

\subsection{Enumeration of boundary changes}
The Farey pairs in \eqref{eq:farey} enumerate every sector
at one order. Enumerating instead the next root to change
its boundary groups all the unchanged orders together. At $t_0=N+1$ take
$\e(j/t_0)$, $1\le j<t_0$, and put $g=\gcd(j,t_0)$.
A \emph{split} inserts a new root between the old endpoints.
Here $g=1$. Up to reflection keep
$2\le j<t_0/2$. If $q=j^{-1}\pmod {t_0}$, the parent
denominators are $q$ and $t_0-q$. The omitted outermost
split has denominator one. A \emph{multiple change} adds a larger polygon with an
old endpoint as vertex. Here $g>1$, so use all $j$. Set $d=t_0/g$, $p=j/g$ and
$e=t_0-(p^{-1}\bmod d)$. This gives the forward old
neighbor of $p/d$ and accounts for both sides up to reflection.
Let $\varphi(t_0)$ count the integers from $1$ to $t_0$
coprime to $t_0$. There are $\varphi(t_0)/2-1$ splits
and $t_0-1-\varphi(t_0)$ multiple changes. A test just before
a third side is added is attached to $j=t_0-2$ at even $t_0$
and to $j=3$ also when $t_0=8$. That earlier test is at
$t_0-2$. In particular the indices distinguish the block end
from the actual order at a change.

For a direct check at each original order, enumerate
all coprime pairs satisfying \eqref{eq:farey}.
After identifying reflections and removing the first chord,
the number is $\tfrac12\sum_{k\le n}\varphi(k)-1$.
Group them by $(N,d,e)$ or transfer to the next even cutoff
as in Section~\ref{sec:completion}. The exact roster in
\win{roots.py}{\texttt{roots.py}} uses the inverse
construction and independently compares the incidences.
The $6$--$25$ ledger in
\win{paper.py}{\texttt{paper.py} \texttt{--index}} splits
the groups where the polygon boundary changes. It computes
the original order interval for each test and removes each
incidence from the roster once. It also checks the transfer
inequalities for the added polygons against the two original
sides. These comparisons prove that the selected tests leave
no sector unassigned.

\subsection{Finite proof inputs}
For each indexed exclusion, retain the bounds and
parameter choices under which its proof was established.
The dependencies of Proposition~\ref{prop:finite}
are linked below at fixed Git commits.

The \href{\repo}{companion repository} includes the proof
sources in three frozen directories and gives the original
file identities in \texttt{PROVENANCE.json}.
The commands in \href{\repo/blob/submission-draft-v1/REPRODUCING.md}
{\texttt{REPRODUCING.md}} run these copies directly.

The upper-order and Fourier proofs use the
\win{PAPER.txt}{all-order composition at \texttt{e18245e9}}.
For the earlier cut proofs, let T denote
\texttt{0bdcfc09} and H denote \texttt{32f9b506}
in \texttt{notes/stopped-angular-cuts}.
The monospaced names below identify the linked proof
files, checkers, and settings.

\begin{center}
\small
\begin{tabular}{@{}rllr@{}}
\toprule
End orders & Method & Proof input & Groups used\\
\midrule
$40$--$89$ & Half-turn forward bound &
 \win{HALFTURN.txt}{\texttt{HALFTURN}} with \win{bridge.py}{\texttt{bridge.py}} & $1{,}399$\\
$40$--$89$ & Finite angular proof &
 \cut{PM-FROM-40.md}{\texttt{PM-FROM-40}, T} & $781$\\
$29$--$39$ & One chord test &
 \cut{ONE-CHORD-TEST-FROM-TWENTY-NINE.md}{\texttt{ONE-CHORD-TEST}, T} & $253$\\
$26$--$28$ & Selected radial prefix &
 \cut{SELECTING-A-RADIAL-PREFIX.md}{\texttt{SELECTING-A-RADIAL-PREFIX}, T} & $49$\\
$23$--$25$ & Selected radial prefix &
 \cut{SELECTING-A-RADIAL-PREFIX.md}{\texttt{SELECTING-A-RADIAL-PREFIX}, T} & $30$\\
\bottomrule
\end{tabular}
\end{center}

The finite cut arguments use the angular budget in
\eqref{eq:budget} with the rescaling and estimates of \cut{SMALL-ORDERS.md}{\texttt{SMALL-ORDERS}}
and \cut{THROUGH-TWENTY-NINE.md}{\texttt{THROUGH-TWENTY-NINE}}.
For example, a trial gap $g>l>1-H$ identifies a prefix
containing all vertices. A stopped return simultaneously
bounds the expected radial loss and the omitted mass.
Here the omitted labels form a \emph{band}, and a
permutation that stays within this band has cycle lengths
at most its size. Let $R$ bound the radial loss of the
selected prefix, let $S$ be the sum of squared omitted
radii, and let $1-c$ bound the projection of the convex
hull of these possible permutation roots in a chosen
direction. The band test uses
\[
                  [c(1-R/l)-o]S\le a_{h+1}R
\]
when the eigenvalue's projection in that direction is
at least $1-o$. The prefix test uses
$\Pj_h$ only after certifying $a_h>0$. This distinction
is essential before an additional side appears. The
calculation checks all angle panels of each selected group.
For the half-turn forward bound keep the B2--B4 estimates of T.
For the one-chord test keep the denser setting at $(29,2,29)$.

The common tests apply to every last block from $26$ onward.
Below $26$ the exceptions are all blocks ending from $6$
through $22$, all ending at $23$ except
$(8,17),(12,17),(12,19),(12,23)$,
only $(2,23),(4,21),(12,13)$ ending at $24$, and
$(13,14),(13,15)$ ending at $25$.
These are $160$ blocks. Including their $11$ before-change
tests, Appendix~\ref{app:fourier} discharges $35$ and the
following finite cut inputs from H discharge $136$.

\begin{description}[leftmargin=2.2em,style=nextline]
\item[Order 12.]
\hist{DIRECT-12.txt}{\texttt{DIRECT-12}} for $(3,10),(4,9)$ and
\hist{SIX-SEVEN-12.txt}{\texttt{SIX-SEVEN-12}} for $(6,7)$.
\item[Order 13.]
\hist{NEGATIVE-PHASE-13.txt}{\texttt{NEGATIVE-PHASE-13}} for $(2,13)$,
\hist{FIXED-TAIL-PHASE.txt}{\texttt{FIXED-TAIL-PHASE}} for $(3,11)$,
and \hist{THREE-NORMALS-13.txt}{\texttt{THREE-NORMALS-13}} for $(7,8)$.
Use \hist{SEVEN-NINE-COVER.txt}{\texttt{SEVEN-NINE-COVER}}
and \hist{SEVEN-TEN-13.txt}{\texttt{SEVEN-TEN-13}} for $(7,9)$ and
$(7,10)$. Use \hist{THREE-SEVENS-13.txt}{\texttt{THREE-SEVENS-13}}
for $(7,11)$, $(7,12)$, and $(7,13)$.
Follow \win{ORDER-13.txt}{\texttt{ORDER-13}}, Section 3, including
\texttt{extra919}, the $.625$ boundary, and the complementary
regions of $(7,9)$.
\item[Orders 14--21.]
Use the direct parts of the corresponding \texttt{ORDER-}$n$
proofs at H, starting with \hist{ORDER-14.txt}{\texttt{ORDER-14}}.
Keep \texttt{test896}, the overlapping hull-vertex-count
cases at $18$,
the \hist{PREFIX-CYCLE.txt}{\texttt{PREFIX-CYCLE}}
normalization in Section 3, and both direct cases in
\hist{TWENTY.txt}{\texttt{TWENTY}}.
\item[Orders 22--25.]
At $22$ use \hist{BACKWARD.txt}{\texttt{BACKWARD}} with
\hist{DESCENT.txt}{\texttt{DESCENT}} and
\hist{ROTATION.txt}{\texttt{ROTATION}}.
At $23$ use \hist{TWO-POINT.txt}{\texttt{TWO-POINT}}. At $24$
and $25$ use \hist{CHAIN-ENERGY.txt}{\texttt{CHAIN-ENERGY}}
and \hist{ODD-BLOCKS.txt}{\texttt{ODD-BLOCKS}}.
\end{description}

The direct cut proofs use the same radial and angular budgets
with additional restrictions available at small ranks.
For example, in the backward test suppose two cuts $i<j$
have gaps at least $X_0,Y_0>0$ and their intervening block
costs at least $Y_0$ when both cuts are preserved. Every draw
breaks at least one cut or pays that angular cost. Therefore
\[
  1\le \frac{R_i}{X_0}+\frac{R_j}{Y_0}
          +\frac{U_j-U_i}{Y_0}
    \le E\mu_i\left(\frac{i-w_i}{X_0}+\frac{j-w_i}{Y_0}\right),
  \qquad w_i=\frac{U_i}{E\mu_i}.
\]
The term $U_j$ cancels by \eqref{eq:budget}.
Since $\mu_i\le1$, the two hypothetical gaps bound
the angular loss at every earlier cut:
$w_l\le(iY_0+jX_0-X_0Y_0/E)/(X_0+Y_0)$ for $l\le i$.
Near the negative axis, an odd preserving block also constrains
the costs on breaking draws. One odd cycle must wind around
the circle of directions modulo $\pi$. Its antipodal errors
cover the spacings of that circle, so a small cost on
preservation forces the spacings to be close to equal. The
resulting spacing bounds give a cost for rows staying inside
on a breaking draw. The estimates in \texttt{BACKWARD} and \texttt{ODD-BLOCKS}
use these restrictions to strengthen the local radius bounds.

The four earlier tests before a third side are Fourier cases
at actual orders $6$ for $(3,5),(4,5)$, $8$ for $(5,6)$, and
$10$ for $(6,7)$. The other seven have
$d=n/2+1$ and $e=d+1$ at the actual order $n$.
At $12$ use \hist{FIRST-ROOT-RATIOS.txt}{\texttt{FIRST-ROOT-RATIOS}},
Sections 1, 2 and 4, with \texttt{step1199} index 4.
At $24$ use the full actual-order checker.
At $14$ use \hist{EIGHT-NINE-15.txt}{\texttt{EIGHT-NINE-15}},
Section 2, with \texttt{guard824} and only the final zero
removed. At $16$ use \hist{ORDER-17.txt}{\texttt{ORDER-17}},
Section 2, with \texttt{guard543}. At $18$ use the zero
branch of \hist{COMPATIBILITY.txt}{\texttt{COMPATIBILITY}}.
At $20$ use \hist{ORDER-21.txt}{\texttt{ORDER-21}},
Section 6, with \hist{BANDS.txt}{\texttt{BANDS}}. At $22$
use \texttt{TWO-POINT} at $23$ with \texttt{DESCENT}.
Keep the horizon and constants of these stronger arguments
when a zero has been appended. The original matrix and
the padded matrix have the same eigenvalue, and each
permutation in the padded law fixes the zero labels.

\subsection{Verification commands}
From the public companion repository, the packaged commands are
\begin{verbatim}
python3 -I -S -B tools/verify.py inventory
python3 -I -S -B tools/verify.py geometry
python3 -I -S -B tools/verify.py index
python3 -I -S -B tools/verify.py fourier
python3 -I -S -B tools/verify.py upper
python3 -I -S -B tools/verify.py bridge
python3 -I -S -B tools/verify.py selection
python3 -I -S -B tools/verify.py chord
python3 -I -S -B tools/verify.py legacy-cuts
\end{verbatim}
The index entry point reads the exact vendored receipt files
in place of fetching their original Git blobs.
The finite checkers also support individual cases or shards,
as described in \href{\repo/blob/submission-draft-v1/REPRODUCING.md}
{\texttt{REPRODUCING.md}}.
The following original commands identify the corresponding
entry points in the source snapshots.

The geometric and index checks verify coverage.
The matrix and angular checks verify the exclusions
assigned to those cases.
From the root of commit \texttt{e18245e9}, use
Python 3.10 or later and omit \texttt{-O} and \texttt{-OO}
so that every assertion is checked.
\begin{verbatim}
python3 -I -S -B notes/winner-prices/farey.py
python3 -I -S -B notes/winner-prices/roots.py
python3 -I -S -B notes/winner-prices/clock.py
python3 -I -S -B notes/winner-prices/bridge.py --emit residual
python3 -I -S -B notes/winner-prices/paper.py --index
python3 -I -S -B notes/winner-prices/paper.py
\end{verbatim}
The first command is a redundant geometric check through
order $32$. The roots and index commands verify the
coverage and the case identifiers for the earlier proofs.
The index reads source files at revision T, which must
be present in the local Git repository.
The clock command checks both upper-order ranges. The bridge
command checks the forward bounds and emits the $781$ residual
triples, one per line. The final command verifies the Fourier
cases, arithmetic bounds, two-form inequalities and
auxiliary Fourier bounds.

For the finite cut cases, use the programs at T from
\texttt{notes/stopped-angular-cuts} with a C++17 compiler.
\begin{verbatim}
python3 -X utf8 -I -S -B select1486-replay.py
python3 -X utf8 -I -S -B one1459-replay.py
python3 -X utf8 -I -S -B replay1376.py
\end{verbatim}
The first command checks all $79$ needed groups using their
retained settings. For the second, the full replay covers
$459$ groups, including the $253$ needed ones. Use
\texttt{roots.py --emit 1459} at \texttt{e18245e9} for
their list and \texttt{--one N d e} at T to run a single
group. The third command checks a superset of the needed
residual groups. To replay only those, intersect its
\texttt{roster(40)} with the emitted residual list. Retain
\texttt{guard1376} and the checked source build, and require
the check to return no open groups in every batch. The older
scaled calculation in that checker has no role in this
composition. At H, use the complete commands with the
listed case proofs at $12$ through $22$, and
\hist{turn23.py}{\texttt{turn23.py}},
\hist{odd24.py}{\texttt{odd24.py}}, and
\hist{odd25.py}{\texttt{odd25.py}} at $23$ through $25$.

\paragraph{Computational evidence.}
When assembling the proof, the Fourier, upper-order
and half-turn forward replays, and the lower source
index, passed on the fixed snapshots. A bounded
finite-cut replay completed fourteen selection groups, and the
separate replay of $(27,14,15)$ passed, including the zero-padded
witnesses before the third side. The other finite cut results
use the cited proof modules and their recorded exact runs.

\paragraph{AI assistance.}
AI systems assisted the research and preparation of the manuscript
and its verification material.

\end{document}